\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Constructive Formalization of Quadratic Residues, Euler's Criterion, Gauss's Lemma, and the Law of Quadratic Reciprocity in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{QuadraticReciprocity.lean}, namespace \texttt{QuadraticReciprocity}) of elementary modular arithmetic and the Law of Quadratic Reciprocity. Starting from primality, B\'ezout's identity, Euclid's lemma, and computable modular inverses over $\mathbb{N}$, we machine-check: (i) Fermat's Little Theorem, the characterization of square roots of unity modulo a prime, and Wilson's theorem via explicit fixed-point-free involution pairing on duplicate-free lists; (ii) the Legendre symbol $(a/p)$ together with a verified Boolean decision procedure for quadratic residuosity; (iii) Euler's criterion in both natural-number and integer-congruence forms, multiplicativity of the Legendre symbol, and the First Supplement $(-1/p) = (-1)^{(p-1)/2}$ (along with its mod-$4$ equivalence); (iv) Gauss's lemma via folded residues in $\{1, \dots, (p-1)/2\}$ and the Second Supplement $(2/p) = (-1)^{(p^2-1)/8}$ (along with its mod-$8$ equivalence); and (v) Eisenstein's lemma relating Gauss's count modulo~$2$ to the floor sum $\sum_{k=1}^{(p-1)/2} \lfloor ak/p \rfloor$, the lattice-point counting identity for distinct odd primes $p$ and $q$, and the Law of Quadratic Reciprocity $(p/q)(q/p) = (-1)^{((p-1)/2)((q-1)/2)}$ together with its symmetric and mod-$4$ forms. The file comprises 1{,}747 lines (75{,}998 bytes, 103 theorems, 15 definitions) and compiles under Lean~4.37.1 with zero imports, zero warnings, zero \texttt{sorry}s, and zero custom axioms. All 26 audited declarations in \texttt{anc/verification.log} rely solely on standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{isQuadResBool\_eq\_true\_iff} using only \texttt{propext} and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

The Law of Quadratic Reciprocity, first proved by Gauss in his \emph{Disquisitiones Arithmeticae} \cite{gauss1801}, is a cornerstone of elementary number theory \cite{ireland1990,hardy2008}. Gauss's third proof, streamlined by Eisenstein \cite{eisenstein1844}, passes from the Legendre symbol to Gauss's count of large least-positive residues, reduces that count modulo~$2$ to a sum of floor terms, and evaluates the sum of two floor sums by counting lattice points inside a rectangle.

This paper accompanies a single-file, zero-dependency Lean~4.37.1 formalization (\texttt{QuadraticReciprocity.lean}, namespace \texttt{QuadraticReciprocity}) that develops the entire proof pipeline from first principles without Mathlib or any external imports. Rather than invoking algebraic library machinery (such as finite fields or \texttt{Finset}), the development uses elementary list combinatorics (\texttt{List.Perm}, \texttt{List.Nodup}, \texttt{listProd}, and \texttt{listSum}) together with explicit pairing involutions and computable definitions for modular inverses and quadratic residuosity. Every theorem is checked directly by the Lean~4.37.1 kernel \cite{moura2021}; the verbatim verification output and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

Note on terminology: the title and formalization emphasize \emph{constructive} combinatorial proofs (explicit B\'ezout induction, linear-search modular inverses, duplicate-free list permutations, and a Boolean quadratic-residuosity decider). In Lean~4, standard tactics such as \texttt{omega} and \texttt{by\_cases} still introduce \texttt{Classical.choice} in the proof terms of most theorems; we report exact per-theorem kernel axiom dependencies transparently in Table~\ref{tab:axioms}.

\section{Divisibility, Primality, and Modular Inverses}

We define primality on $\mathbb{N}$ by \texttt{IsPrime p} $\iff 2 \le p \land \forall d,\, d \mid p \to d = 1 \lor d = p$. Basic consequences establish $p \ge 2$, $p > 0$, $p \bmod 2 = 1$ for $p \ne 2$ (\texttt{IsPrime.odd\_of\_ne\_two}), $p \ge 3$ for odd primes, and $\gcd(p, a) = 1$ whenever $p \nmid a$ (\texttt{IsPrime.gcd\_eq\_one\_of\_not\_dvd}).

\begin{lemma}[B\'ezout's Identity, Euclid's Lemma, and Modular Inverses]
\leavevmode
\begin{enumerate}
\item For all $a, b \in \mathbb{N}$, there exist $x, y \in \mathbb{Z}$ such that $xa + yb = \gcd(a, b)$ (\texttt{bezout}).
\item For every prime $p$ and all $a, b \in \mathbb{N}$, if $p \mid ab$ then $p \mid a$ or $p \mid b$ (\texttt{IsPrime.dvd\_mul}). Consequently, $p \nmid a$ implies $p \nmid a^n$ for all $n \in \mathbb{N}$ (\texttt{IsPrime.not\_dvd\_pow}).
\item For every prime $p$ and $a \in \mathbb{N}$ with $p \nmid a$, there exists $b < p$ such that $ab \equiv 1 \pmod{p}$ (\texttt{exists\_modInv}). Moreover, the computable search function \texttt{modInv p a} satisfies $0 < \mathrm{modInv}(p, a) < p$, $(a \cdot \mathrm{modInv}(p, a)) \bmod p = 1$ (\texttt{modInv\_spec}), and $\mathrm{modInv}(p, \mathrm{modInv}(p, a)) = a \bmod p$ (\texttt{modInv\_modInv}).
\item Cancellation holds modulo a prime: if $p \nmid a$ and $(ax) \bmod p = (ay) \bmod p$, then $x \bmod p = y \bmod p$ (\texttt{mul\_mod\_cancel}).
\end{enumerate}
\end{lemma}
\begin{proof}
B\'ezout's identity is proved by well-founded recursion on the second argument $b$ using the Euclidean identity $\gcd(a, b) = \gcd(b, a \bmod b)$. Euclid's lemma follows by multiplying the B\'ezout relation $xp + ya = 1$ by $b$ and rewriting $ab = pk$. Taking $b = (y \bmod p).\mathrm{toNat}$ yields \texttt{exists\_modInv}, which guarantees that the linear scan \texttt{modInv p a} over \texttt{List.range p} succeeds. Cancellation follows by multiplying both sides by a modular inverse of $a$.
\end{proof}

\section{List Combinatorics, Fermat's Little Theorem, and Wilson's Theorem}

To avoid finite-set library dependencies, we define \texttt{listProd}, \texttt{listSum}, \texttt{range1 n} $= [1, 2, \dots, n]$, and factorial \texttt{fact n} directly on \texttt{List Nat}, proving permutation invariance (\texttt{listProd\_perm}, \texttt{listSum\_perm}) and a finite pigeonhole-style permutation criterion: any two duplicate-free lists of equal length with $l_1 \subseteq l_2$ are permutations of each other (\texttt{perm\_of\_nodup\_subset\_len}). We also prove \texttt{nodup\_map\_of\_injOn}, preserving duplicate-freeness under maps injective on the list's elements.

\begin{lemma}[Involution Pairing Products]
Let $l$ be a duplicate-free list of natural numbers, and let $f : \mathbb{N} \to \mathbb{N}$ be a fixed-point-free involution mapping $l$ into itself.
\begin{enumerate}
\item If $p$ is prime and $(x \cdot f(x)) \bmod p = 1$ for all $x \in l$, then $\mathrm{listProd}(l) \bmod p = 1$ (\texttt{listProd\_pairing\_inv}).
\item For any $p, a \in \mathbb{N}$, if $(x \cdot f(x)) \bmod p = a \bmod p$ for all $x \in l$, then $|l|$ is even and $\mathrm{listProd}(l) \bmod p = a^{|l|/2} \bmod p$ (\texttt{listProd\_pairing\_const}).
\end{enumerate}
\end{lemma}
\begin{proof}
Both statements follow by strong induction on $|l|$. If $l$ is empty the conclusion is immediate. For $l = x :: \mathrm{rest}$, the hypothesis forces $y = f(x) \in \mathrm{rest}$. Removing $y$ yields a strictly shorter duplicate-free list $\mathrm{rest}'$ closed under $f$ (since $f$ is an involution), and applying permutation invariance factors out the pair $x \cdot y$.
\end{proof}

\begin{theorem}[Fermat's Little Theorem and Wilson's Theorem]
Let $p$ be prime.
\begin{enumerate}
\item If $p \nmid a$, then $a^{p-1} \bmod p = 1$ (\texttt{fermat\_little}). For all $a \in \mathbb{N}$, $a^p \bmod p = a \bmod p$ (\texttt{fermat\_little\_all}).
\item For all $x \in \mathbb{N}$, $x^2 \bmod p = 1 \iff x \bmod p = 1 \lor x \bmod p = p - 1$ (\texttt{sq\_mod\_eq\_one\_iff}).
\item $(p - 1)! \bmod p = p - 1$ (\texttt{wilson}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), mapping $k \mapsto (ak) \bmod p$ permutes $[1, \dots, p-1]$ by cancellation and Euclid's lemma, giving $a^{p-1}(p-1)! \equiv (p-1)! \pmod{p}$; since $p \nmid (p-1)!$, cancellation gives $a^{p-1} \equiv 1 \pmod{p}$. For (2), $x^2 \equiv 1 \pmod{p}$ gives $p \mid (r - 1)(r + 1)$ for $r = x \bmod p \in \{1, \dots, p-1\}$, and Euclid's lemma forces $r = 1$ or $r = p - 1$. For (3), the case $p = 2$ is immediate; for odd $p \ge 3$, \texttt{modInv p} is a fixed-point-free involution on $[2, \dots, p-2]$ by (2), so \texttt{listProd\_pairing\_inv} gives $\prod_{k=2}^{p-2} k \equiv 1 \pmod{p}$, and multiplying by $p - 1$ yields $(p - 1)! \equiv p - 1 \pmod{p}$.
\end{proof}

\section{Quadratic Residues, the Legendre Symbol, and Euler's Criterion}

We define integer congruence modulo $m$ as \texttt{ZModEq m x y} ($x \equiv y \pmod{m}$), written $x \equiv y\ \texttt{[ZMOD }m\texttt{]}$, meaning $x \bmod m = y \bmod m$ on $\mathbb{Z}$, and establish reflexivity, symmetry, transitivity, congruence under multiplication and exponentiation, and compatibility with natural-number modular equality. For $p \ge 3$, distinct values in $\{-1, 0, 1\}$ are incongruent modulo~$p$ (\texttt{eq\_of\_mem\_sign\_zmod}), allowing congruences between sign-valued expressions to be upgraded directly to integer equalities.

\begin{definition}[Quadratic Residuosity and Legendre Symbol]
For $p, a \in \mathbb{N}$, define \texttt{IsQuadRes p a} $\iff p \nmid a \land \exists x \in \mathbb{N},\, x^2 \bmod p = a \bmod p$. Its computable Boolean counterpart \texttt{isQuadResBool p a} checks $a \bmod p \ne 0$ and searches \texttt{List.range p} for a square root modulo~$p$; for $p > 0$, \texttt{isQuadResBool p a = true} $\iff$ \texttt{IsQuadRes p a} (\texttt{isQuadResBool\_eq\_true\_iff}). For $a \in \mathbb{Z}$, the Legendre symbol \texttt{legendre p a} returns $0$ if $a \bmod p = 0$, $1$ if \texttt{isQuadResBool p (a \% p).toNat} is \texttt{true}, and $-1$ otherwise.
\end{definition}

We verify the characterization lemmas \texttt{legendre\_congr}, \texttt{legendre\_eq\_zero\_iff}, \texttt{legendre\_natCast\_eq\_one\_iff}, \texttt{legendre\_natCast\_eq\_neg\_one\_iff}, and \texttt{legendre\_one}.

\begin{theorem}[Euler's Criterion, Multiplicativity, and First Supplement]
Let $p$ be an odd prime and $a, b \in \mathbb{Z}$ (or $a \in \mathbb{N}$ in (1)).
\begin{enumerate}
\item For $a \in \mathbb{N}$, \texttt{IsQuadRes p a} $\iff a^{(p-1)/2} \bmod p = 1$ (\texttt{euler\_criterion\_nat\_iff}).
\item For $a \in \mathbb{Z}$, $a^{(p-1)/2} \equiv (a/p) \pmod{p}$ (\texttt{euler\_criterion\_int}), and hence $(a/p) = 1 \iff a^{(p-1)/2} \equiv 1 \pmod{p}$ (\texttt{euler\_criterion}).
\item Multiplicativity: $(ab/p) = (a/p)(b/p)$ (\texttt{legendre\_mul}). In particular, $(-a/p) = (-1)^{(p-1)/2}(a/p)$ (\texttt{legendre\_neg}) and $(a^2/p) = 1$ whenever $a \bmod p \ne 0$ (\texttt{legendre\_sq}).
\item First Supplement: $(-1/p) = (-1)^{(p-1)/2}$ (\texttt{first\_supplement}), and consequently \texttt{IsQuadRes p (p - 1)} $\iff p \bmod 4 = 1$ (\texttt{first\_supplement\_iff}).
\end{enumerate}
\end{theorem}
\begin{proof}
If $a \equiv x^2 \pmod{p}$ with $p \nmid a$, then $a^{(p-1)/2} \equiv x^{p-1} \equiv 1 \pmod{p}$ by \texttt{fermat\_little} (\texttt{euler\_criterion\_nat\_qr}). If $p \nmid a$ and $a$ is a quadratic nonresidue, then $f(k) = (a \cdot \mathrm{modInv}(p, k)) \bmod p$ is a fixed-point-free involution on $[1, \dots, p-1]$ satisfying $k \cdot f(k) \equiv a \pmod{p}$; applying \texttt{listProd\_pairing\_const} and \texttt{wilson} gives $a^{(p-1)/2} \equiv (p - 1)! \equiv p - 1 \pmod{p}$ (\texttt{euler\_criterion\_nat\_nqr}). Reducing an arbitrary integer $a$ to $r = (a \bmod p).\mathrm{toNat}$ yields \texttt{euler\_criterion\_int} and \texttt{euler\_criterion}. Multiplicativity and the First Supplement then follow from \texttt{eq\_of\_mem\_sign\_zmod} since both sides lie in $\{-1, 0, 1\}$.
\end{proof}

\section{Gauss's Lemma and the Second Supplement}

For an odd prime $p$, put $h(p) := (p - 1)/2$ (\texttt{halfP p}), so $h(p) = \lfloor p/2 \rfloor$ and $2h(p) + 1 = p$. For $a, k \in \mathbb{N}$, define the least nonnegative residue $r_k = (ak) \bmod p$ (\texttt{gaussRes p a k}), the folded residue
\[
s_k = \begin{cases} p - r_k & \text{if } r_k > \lfloor p/2 \rfloor, \\ r_k & \text{otherwise} \end{cases}
\]
(\texttt{gaussAbs p a k}), and Gauss's count
\[
\mu(p, a) := \bigl|\{\,k \in \{1, \dots, h(p)\} : (ak) \bmod p > \lfloor p/2 \rfloor\,\}\bigr|
\]
(\texttt{gaussCount p a}).

\begin{theorem}[Gauss's Lemma and Second Supplement]
Let $p$ be an odd prime.
\begin{enumerate}
\item For every $a \in \mathbb{N}$ with $p \nmid a$, the map $k \mapsto s_k$ permutes $[1, \dots, h(p)]$ (\texttt{gaussAbs\_map\_perm}), and $(a/p) = (-1)^{\mu(p, a)}$ (\texttt{gauss\_lemma}).
\item Second Supplement: $(2/p) = (-1)^{(p^2 - 1)/8}$ (\texttt{second\_supplement}), and equivalently \texttt{IsQuadRes p 2} $\iff p \bmod 8 = 1 \lor p \bmod 8 = 7$ (\texttt{second\_supplement\_iff}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), each $s_k$ lies in $\{1, \dots, h(p)\}$. If $s_j = s_k$, then either $r_j = r_k$ (forcing $j = k$ by cancellation) or $r_j + r_k = p$ (forcing $p \mid a(j + k)$, impossible since $p \nmid a$ and $2 \le j + k < p$). Thus $k \mapsto s_k$ is injective on \texttt{range1 (halfP p)} and hence a permutation by \texttt{perm\_of\_nodup\_subset\_len}. By induction on the list (\texttt{listProd\_gauss\_congr}),
\[
a^{h(p)}\, h(p)! \equiv \prod_{k=1}^{h(p)} r_k \equiv (-1)^{\mu(p,a)} \prod_{k=1}^{h(p)} s_k = (-1)^{\mu(p,a)}\, h(p)! \pmod{p}.
\]
Canceling $h(p)!$ (coprime to $p$) gives $a^{h(p)} \equiv (-1)^{\mu(p,a)} \pmod{p}$; combining with \texttt{euler\_criterion\_int} and \texttt{eq\_of\_mem\_sign\_zmod} yields \texttt{gauss\_lemma}.

For (2), since $p \ge 3$ we have $p \nmid 2$. For $k \in \{1, \dots, h(p)\}$, $2k < p$, so $(2k) \bmod p = 2k$, and $2k > \lfloor p/2 \rfloor \iff k > \lfloor p/4 \rfloor$. Hence $\mu(p, 2) = h(p) - \lfloor p/4 \rfloor$ (\texttt{gaussCount\_two}). Writing $p = 8q + r$ with $r \in \{1, 3, 5, 7\}$ verifies the parity identity $(h(p) - \lfloor p/4 \rfloor) \bmod 2 = ((p^2 - 1)/8) \bmod 2$ (\texttt{second\_supplement\_parity}) in all four residue classes modulo~$8$, yielding \texttt{second\_supplement} and \texttt{second\_supplement\_iff}.
\end{proof}

\section{Eisenstein's Lemma and the Law of Quadratic Reciprocity}

Define the Eisenstein floor sum
\[
S(p, a) := \sum_{k=1}^{h(p)} \lfloor ak/p \rfloor
\]
(\texttt{floorSum p a}).

\begin{theorem}[Eisenstein's Lemma]
For every odd prime $p$ and every odd $a \in \mathbb{N}$ with $p \nmid a$,
\[
\mu(p, a) \bmod 2 = S(p, a) \bmod 2 \qquad (\texttt{eisenstein\_parity}),
\]
and therefore $(a/p) = (-1)^{S(p, a)}$ (\texttt{eisenstein\_lemma}).
\end{theorem}
\begin{proof}
For each $k$, Euclidean division writes $ak = p\lfloor ak/p \rfloor + r_k$. If $r_k > \lfloor p/2 \rfloor$, then $ak + s_k = p\lfloor ak/p \rfloor + p \equiv p\lfloor ak/p \rfloor + 1 \pmod{2}$ (since $p$ is odd); otherwise $ak + s_k = p\lfloor ak/p \rfloor + 2r_k \equiv p\lfloor ak/p \rfloor \pmod{2}$. Summing over $l = [1, \dots, h(p)]$ by induction (\texttt{listSum\_gauss\_parity}) yields
\[
\Bigl(a \sum_{k=1}^{h(p)} k + \sum_{k=1}^{h(p)} s_k\Bigr) \bmod 2 = \bigl(p\, S(p, a) + \mu(p, a)\bigr) \bmod 2.
\]
By \texttt{gaussAbs\_map\_perm} and \texttt{listSum\_perm}, $\sum s_k = \sum k$, so the left-hand side is $(a + 1)\sum k \equiv 0 \pmod{2}$ because $a$ is odd. Since $p$ is odd, the right-hand side reduces to $(S(p, a) + \mu(p, a)) \bmod 2$, proving \texttt{eisenstein\_parity}. Combining with \texttt{gauss\_lemma} gives \texttt{eisenstein\_lemma}.
\end{proof}

\begin{lemma}[Lattice-Point Counting Identity]
For distinct odd primes $p$ and $q$,
\[
S(p, q) + S(q, p) = h(p)\, h(q) \qquad (\texttt{floorSum\_add\_eq}).
\]
\end{lemma}
\begin{proof}
Consider the grid $X \times Y = \{1, \dots, h(p)\} \times \{1, \dots, h(q)\}$. For each $x \in X$, Euclid's lemma ensures $p \nmid qx$ (since $p \ne q$ and $1 \le x < p$), so $py \ne qx$ for all $y \in Y$. Moreover, $2qx \le q(p-1) < p(q+1) = 2p(h(q)+1)$, implying $\lfloor qx/p \rfloor \le h(q)$ (\texttt{div\_le\_halfP}). Hence $py < qx \iff y \le \lfloor qx/p \rfloor$ (\texttt{mul\_lt\_mul\_iff\_le\_div}), so
\[
S(p, q) = \sum_{x \in X} \bigl|\{y \in Y : py < qx\}\bigr|.
\]
By symmetry and a summation-swap lemma on lists (\texttt{listSum\_map\_filter\_swap}),
\[
S(q, p) = \sum_{y \in Y} \bigl|\{x \in X : qx < py\}\bigr| = \sum_{x \in X} \bigl|\{y \in Y : qx < py\}\bigr|.
\]
Since the strict inequalities $py < qx$ and $qx < py$ partition $Y$ for every $x \in X$ (\texttt{length\_filter\_partition}), adding the two sums yields $\sum_{x \in X} |Y| = h(p)\, h(q)$.
\end{proof}

\begin{theorem}[Law of Quadratic Reciprocity]
Let $p$ and $q$ be distinct odd primes.
\begin{enumerate}
\item Product form (\texttt{quadratic\_reciprocity}):
\[
\left(\frac{p}{q}\right)\left(\frac{q}{p}\right) = (-1)^{\frac{p-1}{2}\cdot\frac{q-1}{2}}.
\]
\item Symmetric form (\texttt{quadratic\_reciprocity\_eq}):
\[
\left(\frac{p}{q}\right) = (-1)^{\frac{p-1}{2}\cdot\frac{q-1}{2}}\left(\frac{q}{p}\right).
\]
\item Mod-$4$ form (\texttt{quadratic\_reciprocity\_mod4}):
\[
\left(\frac{p}{q}\right) = \begin{cases}
-\left(\frac{q}{p}\right) & \text{if } p \equiv 3 \pmod{4} \text{ and } q \equiv 3 \pmod{4}, \\[4pt]
\left(\frac{q}{p}\right) & \text{otherwise.}
\end{cases}
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Since $p$ and $q$ are distinct primes, $q \nmid p$ and $p \nmid q$. Applying \texttt{eisenstein\_lemma} twice and invoking \texttt{floorSum\_add\_eq} yields
\[
\left(\frac{p}{q}\right)\left(\frac{q}{p}\right)
= (-1)^{S(q, p)}(-1)^{S(p, q)}
= (-1)^{S(p, q) + S(q, p)}
= (-1)^{h(p)\, h(q)}.
\]
Multiplying both sides by $(q/p)$ and using $(q/p)^2 = 1$ gives (2), and case-splitting on $p \bmod 4$ and $q \bmod 4$ evaluates the parity of $\frac{p-1}{2}\cdot\frac{q-1}{2}$ to yield (3).
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{QuadraticReciprocity.lean} (1{,}747 lines, 75{,}998 bytes, 103 theorems, 15 definitions) compile under Lean~4.37.1 with zero imports, exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists the complete 26-declaration \texttt{\#print axioms} audit matching \texttt{anc/verification.log} verbatim.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
B\'ezout's identity & \texttt{bezout} & \texttt{propext, Classical.choice, Quot.sound} \\
Euclid's lemma & \texttt{IsPrime.dvd\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Existence of inverse & \texttt{exists\_modInv} & \texttt{propext, Classical.choice, Quot.sound} \\
Computable inverse spec & \texttt{modInv\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Fermat's little theorem & \texttt{fermat\_little} & \texttt{propext, Classical.choice, Quot.sound} \\
Fermat (all $a$) & \texttt{fermat\_little\_all} & \texttt{propext, Classical.choice, Quot.sound} \\
Square roots of $1$ & \texttt{sq\_mod\_eq\_one\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Wilson's theorem & \texttt{wilson} & \texttt{propext, Classical.choice, Quot.sound} \\
QR Boolean decider & \texttt{isQuadResBool\_eq\_true\_iff} & \texttt{propext, Quot.sound} \\
Euler's criterion ($\mathbb{N}$) & \texttt{euler\_criterion\_nat\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler's criterion ($\mathbb{Z}$) & \texttt{euler\_criterion\_int} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler's criterion (combined) & \texttt{euler\_criterion} & \texttt{propext, Classical.choice, Quot.sound} \\
Legendre multiplicativity & \texttt{legendre\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Negation identity & \texttt{legendre\_neg} & \texttt{propext, Classical.choice, Quot.sound} \\
Square identity & \texttt{legendre\_sq} & \texttt{propext, Classical.choice, Quot.sound} \\
First supplement & \texttt{first\_supplement} & \texttt{propext, Classical.choice, Quot.sound} \\
First supplement (mod~$4$) & \texttt{first\_supplement\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Gauss's lemma & \texttt{gauss\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Second supplement & \texttt{second\_supplement} & \texttt{propext, Classical.choice, Quot.sound} \\
Second supplement (mod~$8$) & \texttt{second\_supplement\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Eisenstein parity & \texttt{eisenstein\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
Eisenstein's lemma & \texttt{eisenstein\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Lattice-point identity & \texttt{floorSum\_add\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Quadratic reciprocity & \texttt{quadratic\_reciprocity} & \texttt{propext, Classical.choice, Quot.sound} \\
QR (symmetric form) & \texttt{quadratic\_reciprocity\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
QR (mod-$4$ form) & \texttt{quadratic\_reciprocity\_mod4} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 26-declaration Lean~4.37.1 kernel axiom audit of \texttt{QuadraticReciprocity.lean} (namespace \texttt{QuadraticReciprocity}), matching \texttt{anc/verification.log} verbatim.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}